\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb,mathtools,microtype}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\newcommand\E{\mathbb E}
\newcommand\PP{\mathbb P}
\newcommand\one{\mathbf 1}
\newcommand\TV{\operatorname{TV}}
\newcommand\Var{\operatorname{Var}}
\newcommand\KL{\operatorname{KL}}
\newcommand\arc[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks
\title[Sample-only coupling with a retained draw]{Optimal rates for sample-only coupling with a retained draw on countable alphabets}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{2 January 2027}
\subjclass[2020]{Primary 60E15, 62L12; Secondary 68W20, 62G05}
\keywords{maximal coupling, sample access, retained draw, total variation, power laws, sequential sampling, speculative decoding}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal rates for sample-only coupling with a retained draw on countable alphabets}}
\begin{document}
\begin{abstract}
A draw from an unknown discrete law is on file. We seek a partner from a second sampler, preserving its law for every pair of inputs. We determine the optimal order of mismatch at every coincident pair of countable laws under a mean budget $n$ and a hard cap $H$. One rule attains all these bounds. We give sharp rates for power laws with vanishing relative changes and for mixtures with irregular changes controlled by two crossing indices. For two coins we determine the mean-budget minimax excess over both orders of any pair. For fixed distinct interior biases the mean and deadline costs add asymptotically, even at their transition. We also find a separation between two ways of batching the samples. At a fixed nondegenerate finite law, one randomly sized batch achieves the sequential order at equality. When $H\ge n^2$, asymptotically $\log_2\log n$ deterministic checkpoints are necessary and sufficient to reach order $1/n$. For a retained random list and a known target we give the sharp worst-case cost of using a finite number of list simulations.
\end{abstract}
\maketitle

\section{What can be recovered from samples?}
Suppose an expensive computation has already been performed on $X$. After a change of model we need $Y$ with the new distribution. A match permits reuse whenever the computation depends only on the label. At issue is how much agreement is lost when neither model reveals its probabilities.

Let $A_1,A_2,\ldots$ and $B_1,B_2,\ldots$ be independent iid streams of respective laws $P=(p_i)$ and $Q=(q_i)$ on a countable alphabet. Keep $X=A_1$. A rule may use private randomness and adaptively read either stream. It must return $Y\sim Q$ for \emph{every} pair, counting the retained draw in the first budget. Impose on each stream
\[
                    \E\tau\le n,\qquad \tau\le H\quad\text{a.s.},
                   \qquad 1\le n\le H
\]
with integer budgets. Write $d=\TV(P,Q)=\frac12\sum_i|p_i-q_i|$ and
\[
 \Delta=\PP(X\ne Y)-d=\sum_i e_i,\qquad
 e_i=\min(p_i,q_i)-\PP(X=Y=i).
\]
Let $\mathcal E_{n,H}(P,Q)$ denote the infimum of $\Delta$ over rules with these universal guarantees. The mean lower bounds for Theorems~\ref{th:equality} and~\ref{th:drift} below need the constraint only at the evaluated pair. The binary comparisons and the batching results use universal budgets.

Lee \cite{Lee} introduced this retained-draw formulation and obtained matching orders under two power-law regimes. We first resolve adaptation at equality for arbitrary countable laws. In Lee's notation put
\[
 a_i=p_i(1-p_i),\quad
 \Phi_n(P)=\inf_I\left\{\frac1n\left(\sum_{i\in I}\sqrt{a_i}\right)^2
                         +\sum_{i\notin I}a_i\right\},\qquad
 \Psi_H(P)=\sum_i\min\{a_i,\sqrt{a_i/H}\}.
\]
The infimum ranges over subsets of the alphabet. Comparisons $\asymp$ in the first theorem have absolute constants.

\begin{thm}[Simultaneous adaptation at equality]\label{th:equality}
One rule, given only $n,H$, obeys both budgets and preserves the output law for every pair. At every countable law $P$ its mismatch satisfies
\[
  \PP_{P,P}(X\ne Y)\asymp \mathcal E_{n,H}(P,P)
                \asymp \Phi_n(P)+\Psi_H(P).
\]
\end{thm}

For a uniform law on $v\ge2$ labels this is of order
$\min(1,v/n+\sqrt{v/H})$. Indeed in $\Phi_n$ one either keeps at least half the labels or pays for the omitted half. The same rule covers distributions for which $\sum_i\sqrt{p_i}=\infty$ and no regularity of the tail is available.

The next theorem addresses intermediate changes in the masses. Suppose that in some common ordering of the union of supports,
\begin{equation}\label{eq:power}
 p_i\asymp q_i\asymp i^{-\alpha},\quad
 \frac{|p_i-q_i|}{p_i+q_i}\asymp i^{-\gamma}
       \quad\text{for all sufficiently large } i,
       \qquad \alpha>1,\quad 0\le\gamma<\infty .
\end{equation}
Call $i$ tied if $p_i=q_i>0$. Allow also $\gamma=\infty$, meaning that the tail masses agree. Finite initial segments may have one-sided zeros. Set $L(x)=\log(2x)$.

\begin{thm}[Vanishing relative changes]\label{th:drift}
Under \eqref{eq:power}, $\mathcal E_{n,H}(P,Q)\asymp U(n)+W(H)$ with the following rates as $n\to\infty$, uniformly in $H\ge n$. Constants can depend on the pair. One rule achieves them without knowing the exponents, comparison constants, ordering or tie status, and has universal budgets and output law.
\[
\begin{array}{lll}
\text{Regime}&U(n)& W(H)\\ \hline
1<\alpha<2 & n^{1-\alpha}& H^{1/\alpha-1}\\
\alpha=2,\ \gamma=0& n^{-1}& H^{-1/2}\\
\alpha=2,\ \gamma>0& n^{-1}L(n)^2& H^{-1/2}L(H)\\
\alpha>2,\ \text{some tie}& n^{-1}& H^{-1/2}\\
\alpha>2,\ \text{no tie}
 & n^{-(\alpha+\gamma-1)/(1+\gamma)}
 & H^{-(\alpha+\gamma-1)/(\alpha+2\gamma)}
\end{array}
\]
\end{thm}

Thus for $\alpha=3$, $\gamma=1$ and no tie, the optimal order is $n^{-3/2}+H^{-3/5}$. To realize this example take $r_{2j-1}=r_{2j}$ proportional to $j^{-3}$ with sum one. Put $p_{2j-1}=r_{2j-1}(1+1/(2j))$, $p_{2j}=r_{2j}(1-1/(2j))$ and interchange the signs for $Q$. Setting the perturbation to zero at $j=1$ gives the tied rate.

\subsection{What the sampling schedule changes}

A single batch may have a size chosen by private randomness before sampling the fresh observations. Alternatively one may offer fixed checkpoints and decide at each one whether to buy the next block. These have different costs even for two fair coins. For the fair coins at equality and $H\ge n^2$ we obtain
\[
\begin{array}{ll}
\text{one deterministic batch} & n^{-1/2}\\
\text{two deterministic checkpoints} & n^{-3/4}(\log n)^{1/4}\\
\text{one randomly sized batch} & n^{-1}.
\end{array}
\]
These are orders under a mean constraint, so a random batch is sometimes much larger than $n$. The randomization works by correcting the output distribution across sizes. Requiring validity separately at each size would lose the gain. On infinite alphabets even the random batch can lose a power compared with sequential sampling.

\subsection{Relation to prior work}
Ercan \cite[Theorems 1--3]{EC} proves empirical optimality for general rewards under a cap and a sequential estimate for fixed finite constraints. His Theorem~2 uses a stopped walk for a binary minimax problem over joint laws. We use that walk for independent streams and compare the two orders of each particular pair by a relative entropy identity. For a retained draw, Theorem~1 and Lemma~1 of Lee \cite{Lee} identify the cost under a cap and give cyclic matching. Lee's Theorem~3 gives the mean lower bound at equality. Theorem~7 covers power-law equality and uniformly separated relative changes. Section~7 asks for intermediate rates, optimal constants and the effect of batching. Our contribution in Theorem~\ref{th:equality} is the matching universal upper bound over all countable laws. In Theorem~\ref{th:drift} it is the intermediate regime, the effect of ties, and adaptation across the table. We use Lee's cycle, height cutoffs and discovery lookup, giving the accounting below. The pilot determining the length in Theorem~\ref{th:equality} and the choice of heights in Theorem~\ref{th:drift} are different algorithms.

Theorem~\ref{th:envelope} treats irregular mixtures by allowing the small relative changes to occur on a fraction of each block. Theorems~\ref{th:coins}, \ref{th:transition}, \ref{th:batch} and~\ref{th:grid} give the binary comparison and the two batching laws. The random batch uses a multilevel difference of conditional distributions. Random selection of a term of a telescoping sum is familiar from unbiased estimation \cite{RG}. Here every selected term must be converted into a probability vector, with no negative output weights.

The empirical variation estimates are related to \cite{BK,CKW}. Stopped information comparisons are standard in sequential sampling \cite{KCG}. Balanced minibatch transport \cite{Fatras} gives a way of retaining the marginal laws. Our last section treats lists with an unknown simulator law and a known output law. It is distinct from designing a law before learning a target \cite{Ercan} and from optimizing verification given the draft law \cite{SpecTr,TP}.

\section{Two bounds for the cost of agreement}
Let $\widehat P_t,\widehat Q_t$ be empirical frequencies from $t$ draws of each law and put
\[
 D_t=t\,\TV(\widehat P_t,\widehat Q_t),\qquad
 F_t=\E D_t,\qquad M_t=F_t/t.
\]
The sequence $M_t$ decreases weakly by averaging over deletions and convexity.

\begin{lem}[Hard-cap identity and cyclic rule {\cite{EC,Lee}}]\label{le:ring}
Every rule has $\PP(X\ne Y)\ge M_H$. For each deterministic $h$ there is a rule attaining $M_h$ with cap $h$ whose probability of reading past $t<h$ on each stream is $M_t$.
\end{lem}
\begin{proof}
Preassign the two batches and condition on both count vectors. On finite supports the ordering is uniform, and the conditional chance of outputting $i$ must equal the second empirical frequency. Indeed both functions of the counts have expectation $q_i$ for all input laws. Subtract and homogenize on the two simplices. The coefficients of the resulting polynomial of bidegree $(H,H)$ vanish separately. Each count vector uses finite support, giving the assertion also on a countable alphabet. The retained label has the first empirical law. This proves the lower bound.

Arrange $h$ pairs on a cycle starting at the retained slot. From an $A$-slot of label $i$ scan clockwise, adding
$Z_s(i)=\one_{\{A_s=i\}}-\one_{\{B_s=i\}}$ from that slot onward. The first return to zero within $h$ slots identifies the partner, including an immediate return. Reverse the direction and swap the streams to invert each such arc. These assignments match the smaller count for each label. To see this, ignore zero increments except for immediate matches, and cancel adjacent $+,-$ cyclically. The pairs cancelled are precisely first-return pairs, and the residual signs all agree. Complete the partial bijection uniformly. By rotation invariance the partner has the second marginal and mismatch $M_h$. The scan for the retained slot survives $t$ steps precisely when it would be unmatched on the cycle of the first $t$ slots. This gives $M_t$. The whole cycle is known if completion is needed.
\end{proof}

\begin{lem}[Conditional cost for a nearly tied label]\label{le:lower}
Put $g_i=e_i+|p_i-q_i|$ and $b_i=p_i\E[\tau_A-1\mid X=i]$, with zero cost for null labels. For an absolute $c>0$,
\begin{equation}\label{eq:cost}
 g_i\ge c\,\frac{a_i}{1+b_i},\qquad
 \sum_{i\in J}e_i\ge
 c\frac{(\sum_{i\in J}\sqrt{a_i})^2}{n+|J|}
              -\sum_{i\in J}|p_i-q_i|
\end{equation}
for finite $J$. Also, for any $J$,
\begin{equation}\label{eq:search}
 \Delta\ge\sum_{i\in J}\min(p_i,q_i)-n\sup_{i\in J}q_i.
\end{equation}
\end{lem}
\begin{proof}
Take $a_i>0$ and $g_i\le z\le a_i/8$, $z>0$. Conditional on $X=i$, a miss has probability at most $z/p_i$. Increase $p_i$ to $p_i+5z$, rescaling the complement proportionally. The new conditional miss probability is at least
$(p_i+5z-q_i)/(p_i+5z)\ge 2z/p_i$. The binary relative entropy between these experiments is at least $c_0 z/p_i$, by the squared Hellinger bound. Each further first-stream draw costs at most
$25z^2/[(p_i+5z)(1-p_i-5z)]\le C z^2/a_i$ in relative entropy in this direction. The second stream is unchanged. Applying the chain rule to the stopped transcript, conditional on $X=i$, gives $b_i\ge c_1 a_i/z$. This follows by summing the conditional expected log likelihood increments up to the cap. Let $z$ decrease to $g_i$. Larger $g_i$ already satisfy the claim. Cauchy--Schwarz now gives \eqref{eq:cost}.

An output label must have appeared in the second stream, since any finite history missing it could also occur with the label deleted from the second law. The point-mass case is immediate. On each requested second draw the chance of matching $X\in J$ is at most $\sup_J q_i$. Summing proves the search bound of \cite[Lemma 2]{Lee}.
\end{proof}

At equality take $I=\{i:b_i\ge1\}$. Then $\sum_{i\in I}(1+b_i)\le 2n$, and the other labels contribute at least $c\sum_{i\notin I}a_i/2$. This gives the mean lower bound of Theorem~\ref{th:equality}.

\section{A matching window paid for on demand}
A long cycle can be affordable because the retained label usually finds its partner early. We use this same event to pay for learning the length. The auxiliary draws deciding the length must be independent of the cycle. They need only be read if the search is still active.

\begin{lem}[Growth of the empirical discrepancy]\label{le:growth}
For all pairs and integers $b,t\ge1$,
\[
       \tfrac15\sqrt b F_t\le F_{bt}\le bF_t,\qquad
       \Var D_t\le tM_1,\qquad F_t\ge \frac{tM_1}{\sqrt{3(1+tM_1)}} .
\]
At equality $M_t\asymp\Psi_t(P)$ and $M_t\le\Psi_t(P)$.
\end{lem}
\begin{proof}
Use the norm $\|z\|=\sum_i |z_i|/2$ and independent copies $U_j$ of the count difference vector on $t$ pairs. With independent primed copies, symmetrize the differences by independent signs. For real numbers $v_j$, the expected absolute signed sum is at least $(\sum v_j^2/3)^{1/2}$ by interpolation between first, second and fourth moments. Summing over coordinates yields
\[
 2F_{bt}\ge \E\Big\|\sum_{j=1}^b(U_j-U'_j)\Big\|
      \ge\sqrt{b/3}\,\E\|U_1-U'_1\|.
\]
Use $F_t\le\E\|U_1-U'_1\|+\|\E U_1\|$ and $b\|\E U_1\|\le F_{bt}$. The upper bound is the triangle inequality.

For the variance use the independent-coordinate variance bound with the statistic omitting each pair as predictor. The difference is at most one and vanishes if the omitted pair agrees. For a label let $r_i=\PP(Z_1(i)\ne0)\le M_1$. Conditional on its number $N$ of nonzero steps, the mean absolute displacement is smallest for unbiased signs. Indeed the expected absolute value as a function of the sign parameter is a symmetric Bernstein polynomial of a convex sequence, hence convex by taking two differences. It is therefore at least $\sqrt{N/3}$. As $\E\sqrt N\ge(\E N)^{3/2}/\sqrt{\E N^2}$, this gives $tr_i/\sqrt{3(1+tr_i)}$ after averaging, interpreted as zero for $r_i=0$. Sum and use $\sum_i r_i=2M_1$. At equality $r_i=2a_i$ and the upper bounds on the expected absolute displacement are $tr_i$ and $\sqrt{tr_i}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:equality}]
The lower bound follows from the three lemmas. For $n<3000$ use one pair. Indeed $\Phi_n\ge\sum_i a_i/n$. Otherwise set $b=n/3000$ and let $K$ be the largest power of two with $33K\le H$. For each dyadic $t<K$ preassign 32 fresh independent auxiliary batches of $t$ pairs. Stop at the first $t$ where at least two batch values of $D_t$ are at least $b$, or at $K$ by default. Call this length $T$.

Run the cyclic rule of length $T$ on a separate stream of pairs including the retained draw. Conditional on the auxiliary sequences the rule is valid. Read the test for length $t$ only if the forward scan has survived $t$ slots and no previous test stopped. A return within $t$ slots is the same on every longer cycle. At a stop with no match the $t$ slots are all available for completion. The full allocation costs at most $K+32(K-1)$ per stream. If $s_t$ is the probability of reaching the test in the preassigned scheme, the expected cost of the implementation is at most
\[
                 1+33\sum_{t<K,\ t\ {\rm dyadic}} s_t F_t .
\]
Indeed advancing from $t$ to $2t$ costs at most $t$ further cycle pairs, and the scan survives with probability $M_t$ independently of the pilots.

Write $t_*$ for the first dyadic $t\le K$ with $F_t\ge4b$, or $K$ if there is none. Before it, the sum of the $F_t$ is at most $20b/(1-2^{-1/2})$ by applying Lemma~\ref{le:growth} backwards from $t_*/2$. At $t_*$ we have $F_{t_*}\le8b$. At and after a crossing, $F_t$ is nondecreasing along doublings. For each coordinate the expectation of the absolute sum of iid steps from $\{-1,0,1\}$ increases with the number of steps. To see this, orient the drift positively. The one-step expected increment in absolute displacement is the drift times the expected sign of the current sum plus $r_i$ times its probability of being zero. The expected sign is nonnegative by comparison with fair signs.

If $F_t\ge4b$ then $\Var D_t\le 3.5 F_t^2$ by the last two bounds of Lemma~\ref{le:growth} (solve $x^2\le3 F_t^2(1+x)$). The second moment inequality gives $\PP(D_t\ge b)\ge1/8$. Fewer than two successes in 32 trials now has probability at most $(7/8)^{32}+4(7/8)^{31}<1/4$. Independence across tests and $F_{2t}\le2F_t$ bound the sum from the crossing onward by $16b$. This proves the universal mean constraint.

Early stops require two independent large values. Their total contribution to the mismatch is at most
\[
 \binom{32}2\sum_{t<t_*}\frac{F_t^3}{t b^2}
       \le C\frac{F_{t_*}^3}{t_* b^2}\le C' M_{t_*}
\]
by Markov's inequality and the square-root growth bound, with sums over dyadic times. Later lengths cost at most $M_{t_*}$ in mismatch. If $t_*=K$, this is at most $C\Psi_H(P)$ at equality. Otherwise use
\[
       M_{t_*}\le\Psi_{t_*}(P)
            \le\sqrt{n\Phi_n(P)/t_*}+\Phi_n(P).
\]
The last inequality splits the sum at any candidate $I$ and then takes an infimum. Since $t_* M_{t_*}\ge4b$, it implies $M_{t_*}\le C\Phi_n(P)$, proving the claim.
\end{proof}

\section{When almost all masses change}

\subsection{Lower bounds and the price of the deadline}
Write $\rho_i=(p_i+q_i)/2$ and $\theta_i=|p_i-q_i|/(2\rho_i)$ on the union of supports. For $a=\alpha$ and $g=\gamma$ finite put $j_H=H^{1/(a+2g)}$. The contribution of label $i$ to $M_H-d$ is
\[
 w_i(H)=\frac{\E|\sum_{t\le H}Z_t(i)|-H|p_i-q_i|}{2H}.
\]
For absolute positive constants $c,C$,
\begin{equation}\label{eq:cap}
 w_i(H)\le C\min\{\rho_i,\sqrt{\rho_i/H}\}
                          \exp(-cH\rho_i\theta_i^2).
\end{equation}
Indeed, orient the mean positively. The expected negative part divided by $H$ equals $w_i(H)$. Bernstein's inequality bounds the lower-tail probability of reaching zero by $\exp(-c'H\rho_i\theta_i^2)$ since the variance is at most $2H\rho_i$ and centered steps are bounded by two. Cauchy--Schwarz gives the square-root bound. Use the trivial $2\rho_i$ bound when $H\rho_i<1$.

On the tail $r_i\asymp\rho_i$. By the displacement estimate in Lemma~\ref{le:growth}, if $H\rho_i\ge1$ and $\theta_i\sqrt{H\rho_i}$ is sufficiently small, $w_i(H)\ge c_1\sqrt{\rho_i/H}$. If $H\rho_i\le1/4$, the smaller expected count divided by $H$ minus the expected common count divided by $H$ is at least $\min(p_i,q_i)-Hp_iq_i\gtrsim \rho_i$ on the tail. A fixed tie contributes order $H^{-1/2}$.

For finite $g$, summing \eqref{eq:cap} up to $j_H$ on the tail costs at most $C H^{-1/2}j_H^{1-a/2}$ by subdivision into dyadic intervals below $j_H$ and exponential decay. From $j_H$ to $H^{1/a}$ sum $C H^{-1/2}i^{-a/2}$ and above that sum $C i^{-a}$. For $g=\infty$ start the middle sum at one. Untied head terms decay exponentially. To see the lower order in the column $W(H)$ of Theorem~\ref{th:drift}, the far tail always gives $H^{1/a-1}$, and for $g>0$ the interval from $Cj_H$ to $cH^{1/a}$ gives the middle sum up to constants (start at a fixed large index if $g=\infty$). Thus the cap order is determined.

For the mean cost the search bound \eqref{eq:search} on $i>Dn$ with large fixed $D$ gives $\Delta\gtrsim n^{1-a}$. A fixed tie gives $\Delta\gtrsim1/n$ by \eqref{eq:cost}. For $a>2$, $0<g<\infty$ put $m=n^{1/(1+g)}$. Take $J$ from $Dm$ to $2Dm$. The first term in \eqref{eq:cost} is at least $c(Dm)^{2-a}/n$, and the subtracted term is at most $C(Dm)^{1-a-g}$. Choose $D$ sufficiently large. This gives $m^{1-a-g}$ as required. For $a=2$, $g>0$ take $J$ from $\lceil n^{1/(1+g)}\rceil$ to $n$, omitting the fixed initial segment and interpreting the left endpoint as one for $g=\infty$. The first term has order at least $(\log n)^2/n$ and the second is $O(1/n)$. Together these prove the lower bounds.

\subsection{The rank and height construction}
We recall precisely the parts of \cite[Algorithm 1, Lemma 3, Theorem 5 and Proposition 6]{Lee} used here. In a cycle of size $h$, cancel a first-return match if its height ever reaches the integer $\ell_i\ge1$ for its label. The heights are determined by independent auxiliary draws. Do not recompute the arcs after deletion. Reversing an arc preserves its maximum height. Complete an unsuccessful forward scan by proposing uniform second slots with replacement until an unmatched one is found, testing by reverse scans. Cache all revealed slots. This realizes the uniformly completed matching of Lemma~\ref{le:ring}.

\begin{lem}[Cost of a height cutoff]\label{le:heights}
The mean number of cycle slots revealed is at most $2+\E\sum_i(\ell_i-1)$. The excess mismatch is at most
\begin{equation}\label{eq:penalty}
                 M_h-d+C\sum_i\rho_i\,\E\big[\ell_i^{-1}
                                       e^{-c\theta_i\ell_i}\big].
\end{equation}
\end{lem}
\begin{proof}
Condition on the auxiliary draws. By averaging over rotations, one can charge one forward and one backward search starting at uniform slots, computing each cost from scratch. Indeed if $u$ of $h$ slots are unmatched, completion occurs with probability $u/h$. When $u>0$ the probability of making proposal $j$ conditional on completion is $(1-u/h)^{j-1}$ and its slot is uniform. The geometric sum gives the backward charge.

Write $u_i=p_i(1-q_i)$ and $v_i=q_i(1-p_i)$, so $r_i=u_i+v_i$. For $r_i>0$ put $s=u_i/r_i$ and $\ell=\ell_i$. Upon departure from zero the embedded walk starts at one with upward probability $s$ in the forward scan and $1-s$ in reverse. Between moves the mean waiting time is $1/r_i$. For the exit from $(0,\ell)$ starting at one write $t(s)$ for the mean moves and $G(s)$ for the probability of hitting $\ell$. The two-point recurrence and summing the drift give
\[
 G(s)=\left(\sum_{k=0}^{\ell-1}((1-s)/s)^k\right)^{-1},\quad
 (2s-1)t(s)=\ell G(s)-1.
\]
Thus $s t(s)+(1-s)t(1-s)=\ell-1$ since $sG(s)-(1-s)G(1-s)=2s-1$, with degenerate values by continuity. These weights include the departure probabilities and the waiting time. Truncating the scans at $h$ can only reduce the charge.

For each label count lost matches from the side with smaller departure probability. A lost arc must reach the cutoff from that side. Its probability is bounded by
$\min(u_i,v_i)G(\min(s,1-s))$. For $s'\le1/2$ the last half of the geometric sum gives
$G(s')\le C\ell^{-1}\exp(-c\ell(1-2s'))$, also for $\ell=1$. Now $|2s-1|=|p_i-q_i|/r_i\ge\theta_i$. Summing proves \eqref{eq:penalty}.
\end{proof}

Independently reserve $T$ pairs, choosing one label from each by a fair coin to obtain draws with law $\rho$. Assign ranks in order of discovery up to rank $K$. A query for label $i$ extends this stream only until it appears, until $K$ distinct labels have appeared or until exhaustion. Let $D(i)$ be the number read from scratch. Then
\[
                    \sum_i\rho_i\E D(i)\le K
\]
by counting first discoveries. The same rotation charge used for Lemma~\ref{le:heights} bounds the extra mean number of pairs by $2K$ for the two initial labels in the forward and reverse searches, including all attempts in the latter.

Write $R_i$ for the discovery rank with no stopping in this auxiliary stream. Under \eqref{eq:power}, for every fixed $b>0$,
\begin{equation}\label{eq:rank}
      \E R_i^b\le C_b i^b,\qquad
      \sum_i\rho_i(1-\rho_i)^T\le C T^{1/a-1}.
\end{equation}
Indeed the discovery order is that of independent exponential clocks of rates $\rho_i$, by superposing Poisson processes. Conditional on the clock of $i$ reading $x$, the mean number of earlier clocks is at most $\sum_j\min(1,x\rho_j)\le C x^{1/a}$. The factorial moments of this count are bounded by the corresponding powers of the mean. Integrate over $x$ for integer moments and then use interpolation. The second estimate follows by splitting the sum at $T^{1/a}$ and grouping smaller indices dyadically.

\subsection{Learning the two exponents}
Take $N=\lfloor n/8\rfloor$ fresh pairs as a pilot, independent of the cycle and the rank stream. Let $U_i,V_i$ be its counts from the two sources. Put
\[
  D=\#\{i:U_i+V_i>0\},\qquad
  J=\#\{i: |U_i-V_i|> N^{1/4}\sqrt{U_i+V_i}\}.
\]
Declare a head tie if some $i$ has $U_i+V_i\ge N/\log N$ and $|U_i-V_i|\le N^{3/4}$.

\begin{lem}[Classification from the pilot]\label{le:pilot}
Except on an event of probability $O_B(N^{-B})$ for every fixed $B$, the head tie decision is correct, $D\asymp N^{1/a}$, and
\[
 J\asymp N^{1/(2(a+2g))}\quad(g<\infty),\qquad J=O(1)\quad(g=\infty).
\]
\end{lem}
\begin{proof}
Poissonize the two pilot sizes independently with means $N$. The indicators for $D$ are then independent with summed mean $\sum_i(1-e^{-2N\rho_i})\asymp N^{1/a}$. Apply the multiplicative Chernoff bound and condition on both sizes being $N$, losing only a factor $O(N)$ by Stirling's formula.

For the other claims work at fixed size. Uniformly for $i\le N^K$, with $K$ any fixed constant, each count differs from its own mean by at most $C_{B,K}(\sqrt{N\rho_i\log N}+\log N)$ outside the stated exceptional probability, by Bernstein and a union bound. Choose $K$ so large that the probability of any observation beyond this range is $O_B(N^{-B})$, by the power-law tail. A counted label in $J$ has $U_i+V_i>\sqrt N$, hence $N\rho_i\gtrsim\sqrt N$. On that range the standardized difference has signal of order $\sqrt{N\rho_i}\theta_i$ and additive noise $O(\sqrt{\log N})$, with the denominator within fixed factors of $\sqrt{N\rho_i}$. Thus for finite $g$ all sufficiently large indices below a small constant times $N^{1/(2(a+2g))}$ qualify, and none above a large constant times this scale qualify. At $g=\infty$ only finitely many can qualify.

A fixed positive tie eventually meets both head tests on this event. In the absence of ties, a label meeting the size test has $i\lesssim(\log N)^{1/a}$ and the mean count difference in absolute value is at least $cN(\log N)^{-1-g/a}$. This exceeds the cutoff plus the noise.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:drift}]
Take $K=\lfloor n/8\rfloor$, $T=\lfloor H/3\rfloor$ and cycle length $h=H-T-N$. For small $n$ use a single pair. Estimate $a$ by $\widehat a=\log N/\log D$, and if $J>\log N$ estimate $g$ by
\[
                 \widehat g=\max\left(0,\frac{\log N}{4\log J}-\frac{\widehat a}{2}\right).
\]
Otherwise declare $g=\infty$. Round estimates within $(\log N)^{-1/2}$ of the boundaries $a=2$ and $g=0$ to those boundaries. Use a single pair after the pilot if the formulas are undefined or $\widehat a\le1$. On the event in Lemma~\ref{le:pilot} the finite estimates have errors $O(1/\log N)$ and all cases are classified correctly for large $n$.

Assign the following scores to ranks $1\le r\le K$ using the estimated parameters in place of $a,g$ and the pilot tie decision. In the last row put $m=K^{1/(1+g)}$.
\[
\begin{array}{ll}
\text{Regime}&s(r)\\ \hline
1<a<2 &(K/r)^{a/2}\\
a=2,\ g=0 & K/r^2+(K/r)^{1/2}\\
a=2,\ g>0 & K/(r L(K))\\
a>2,\ \text{some tie}& K/r^{a/2}\\
a>2,\ \text{no tie}
 &\displaystyle\frac K m
 \begin{cases}
  (m/r)^{1/2},&r\le m,\\
  (m/r)^{a/2},&r>m .
 \end{cases}
\end{array}
\]
For a recorded label let
$\ell_i=1+\lfloor K s(R_i)/\sum_{r=1}^K s(r)\rfloor$, and set $\ell_i=1$ otherwise. Every realization has $\sum_i(\ell_i-1)\le K$. Lemma~\ref{le:heights} and the lookup charge bound the mean by $2+3K+N\le n$ and caching enforces the cap. The output law follows by conditioning on the auxiliary sequences.

It suffices to analyze a good pilot. The exceptional probability is smaller than any of the mean rates. Replacing estimated exponents by true ones changes scores by bounded factors, since all logarithms of the arguments are $O(\log N)$ and the two powers agree at the breakpoint. In each row $\sum_r s(r)\asymp K$ by summation. Thus for recorded labels $\ell_i\gtrsim s(R_i)$. The total cost of labels missing from the $T$ positions is $O(H^{1/a-1})$ by \eqref{eq:rank}. For $R_i>K$ it is $O(K^{1-a})$, since for $i\le K$ one may sum $C_b i^{-a}(i/K)^b$ with $b>a-1$ and bound the remaining tail directly.

For recorded labels use \eqref{eq:penalty}. In rows one, three and four it suffices to ignore the exponential. Summing over $i\le K$ by \eqref{eq:rank} gives, respectively,
\[
 C K^{-a/2}\sum_{i\le K} i^{-a/2},\qquad
 C K^{-1}L(K)\sum_{i\le K}i^{-1},\qquad
 C K^{-1}\sum_{i\le K} i^{-a/2}.
\]
The tail beyond $K$ contributes $O(K^{1-a})$. In row two each fixed head label costs $O(K^{-1})$ by the first term in the score. On the tail $\theta_i$ is bounded below, so the second term and $e^{-x}\le C_b x^{-b}$ give cost bounded by $C i^{-2}(i/K)^2$ for $i\le K$.

In the last row $\theta_i\gtrsim i^{-g}$ at every index. Put $u=a/2>1$. On the recorded event we have
\[
       \ell_i^{-1}\le C m^{-g}\big((R_i/m)^{1/2}+(R_i/m)^u\big).
\]
For $i>m$, averaging and summing with weights $i^{-a}$ gives $O(m^{1-a-g})$. For $i\le m$ use $\ell_i^{-1}e^{-c\theta_i\ell_i}\le C_b i^{gb}\ell_i^{-1-b}$. The moment bound \eqref{eq:rank} gives an expected contribution at most
\[
       C_b i^{-a}m^{-g}(i/m)^{gb+(1+b)/2}.
\]
Choose $b$ large enough that the exponent exceeds $a-1$. Summing again gives $O(m^{1-a-g})$. Together with the cap estimate for $h\asymp H$ this proves all rows.
\end{proof}

\section{Irregular mixtures of changes}

The relative differences need not obey a two-sided power law. We keep $p_i\asymp q_i\asymp i^{-a}$ on a tail, write $\theta_i$ as before and allow arbitrary head masses. Fix a nondecreasing function $G$ on the positive integers with values in $[1,\infty]$. For constants $c,C>0$, $B>1$, assume for all large $k$ that
\begin{equation}\label{eq:envelope}
  \theta_k\ge c/G(k),\qquad
  \#\{i\in[k,Bk]:\theta_i\le C/G(k)\}\ge ck .
\end{equation}
We use $1/\infty=0$. Thus the small changes must recur, while the other labels can change by much more. For example, on every third pair $(i,i+1)$ of consecutive labels take a relative change $1/(2G(i))$ at both labels and on the other pairs take a constant change in $(0,1)$. Use opposite perturbations within each pair as in the introduction. The function $G$ may have arbitrarily large jumps.

For $x\ge1$ put
\[
 m(x)=\max\big(\{1\}\cup\{k:kG(k)\le x\}\big),\qquad
 j(x)=\max\big(\{1\}\cup\{k:k^aG(k)^2\le x\}\big).
\]
\begin{thm}[Two crossing indices]\label{th:envelope}
Under \eqref{eq:envelope} the optimal excess has order $U+W$ where $m=m(n)$, $j=j(H)$ and
\[
\begin{array}{lll}
 &U&W\\ \hline
1<a<2 & n^{1-a}& H^{1/a-1}\\
a=2 & n^{-1}(1+\log(n/m))^2 & H^{-1/2}(1+\log(H^{1/2}/j))\\
a>2,\ \text{some tie} & n^{-1}& H^{-1/2}\\
a>2,\ \text{no tie} & m^{2-a}/n & j^{1-a/2}/\sqrt H .
\end{array}
\]
The first and third rows hold for arbitrary changes without \eqref{eq:envelope}, retaining the tail mass bounds. The upper bounds use universally valid rules with design parameters $a,m$ and, when $a>2$, the presence of a tie. The label ordering and the set of slowly changing labels are unnecessary.
\end{thm}

\begin{proof}
For $x$ large, $G(m(x)+1)>x/(m(x)+1)$ and $G(j(x)+1)^2>x/(j(x)+1)^a$. The inequalities at $m(x)$ and $j(x)$ go the other way, except possibly at index one. Multiplying $x$ by any fixed constant changes either index by bounded factors, since the defining products increase at least linearly.

For the first and third rows no envelope is needed. Drop the exponential in \eqref{eq:cap} and split at $H^{1/a}$. The resulting bound
$C H^{-1/2}\sum_{i\le H^{1/a}}i^{-a/2}+C H^{1/a-1}$
has the stated order. The far tail gives the lower bound in row one and a fixed tie in row three. The corresponding mean lower bounds follow from \eqref{eq:search} and \eqref{eq:cost}, respectively.

For the other rows, use \eqref{eq:cap}. At tail indices $i\le j$ the exponential is at most $\exp(-c'(j/i)^a)$, so this part costs $O(j^{1-a/2}/\sqrt H)$. Above $j$ sum the square-root estimate up to $H^{1/a}$ and the mass estimate thereafter. A finite head contributes $O(H^{-1/2})$ with ties and exponentially little otherwise. For the reverse bound the far tail always costs at least a constant times $H^{1/a-1}$. On each block $[k,Bk]$ with
\[
 D j\le k\le c' H^{1/a}
\]
a positive fraction of indices have $\theta_i\sqrt{H\rho_i}\le C' (j/k)^{a/2}$ by \eqref{eq:envelope} and the failed inequality at $j+1$. For large $D$ and small $c'$ they therefore contribute at least $c''k^{1-a/2}/\sqrt H$. Take successive disjoint blocks with starting indices growing by a factor $\lceil 2B\rceil$. If the interval is empty the far tail already suffices.

For the mean, the search and fixed tie bounds still apply. If $a>2$ with no tie, take the small-change subset in \eqref{eq:envelope} at $k=\lceil Dm\rceil$. In \eqref{eq:cost} its positive term is at least $c k^{2-a}/(n+k)$ and its subtraction is at most $C k^{1-a}m/n$. The ratio of the latter to the former is at most $C'(1/D+m/n)$. Thus for $D$ large and $m/n$ sufficiently small we have the claim. Otherwise the search bound suffices. For $a=2$ take the union of these subsets on disjoint geometric blocks from $Dm$ to $n/B$. The subtraction sums to $O(1/n)$ and the positive term is at least a constant times the squared number of blocks divided by $n$. The search bound covers bounded $n/m$.

For bounded small budgets use a single pair. Otherwise use the same discovery stream and cycle with $K=\lfloor n/8\rfloor$, $T=\lfloor H/3\rfloor$ and no pilot. Use $m=\min\{K,m(n)\}$ in the scores, which changes the original $m(n)$ by at most a bounded factor. For the first and third rows use the corresponding scores of Theorem~\ref{th:drift}, whose estimates ignored all drift. In the other two rows put $A=1+\log(K/m)$ and take
\[
 s(r)=\frac K{r^2}+\frac K m
 \begin{cases}
 (m/r)^{1/2}, & r\le m,\\
 A^{-1}m/r, & r>m,\ a=2,\\
 (m/r)^{a/2}, & r>m,\ a>2 .
 \end{cases}
\]
Again $\sum_{r\le K}s(r)\asymp K$. Use the same normalized integer heights. Missed labels cost $O(K^{1-a}+H^{1/a-1})$. The term $K/r^2$ covers any fixed head ties for $a=2$, by \eqref{eq:rank}. For $a>2$ and $i\le m$ the lower bound $\theta_i\gtrsim m/K$ holds also on the untied head. For $a=2$ it holds outside the head. For the indices with this drift bound, on the event $R_i\le m$ use \eqref{eq:penalty} with $e^{-x}\le C_b x^{-b}$ and \eqref{eq:rank}. For $i\le m$ the contribution is bounded by
\[
 C_b i^{-a}(m/K)(i/m)^{(1+b)/2}.
\]
For $R_i>m$, ignoring the exponential, it is at most
$C_b i^{-a}(m/K)(i/m)^b$ times $A$ if $a=2$, by taking $b>\max\{a,2a-3\}$ throughout, so $(1+b)/2>a-1$. These estimates sum to $O(m^{2-a}/K)$ for $a>2$ and $O(A/K)$ for $a=2$. Finally for $m<i\le K$ the inverse height has expectation on recorded labels at most $C(m/K)(i/m)^{a/2}$ times $A$ if $a=2$. Summation gives the required $U$. The cap comparison applies also at cycle length $H-T\asymp H$.
\end{proof}

For example, if $G(k)=\exp(k^\beta)$ with $\beta>0$, then $m(n)\asymp(\log n)^{1/\beta}$ and $j(H)\asymp(\log H)^{1/\beta}$. For $a>2$ without a tie one gains respective factors $(\log n)^{(a-2)/\beta}$ and $(\log H)^{(a-2)/(2\beta)}$ over the tied rates, even if the exponentially small changes occur only on the prescribed fraction of each block.

\section{The price of exchanging two coins}

For Bernoulli parameters $p,q$ let $\delta=|p-q|$ and, for distinct interior parameters, put
\[
 \lambda=\left|\log\frac{p(1-q)}{q(1-p)}\right|,\qquad
 B_n(p,q)=\frac{2\delta}{\exp(n\lambda)-1}.
\]
Put $B_n(p,p)=2p(1-p)/n$, and $B_n=0$ if either coin is deterministic. Write $\Delta(p,q)$ for the excess of a rule at this ordered input.

\begin{thm}[Sharp comparison under reversal]\label{th:coins}
Under the mean constraints alone, with almost sure termination,
\[
 \inf_{\rm rules}\frac{\Delta(p,q)+\Delta(q,p)}2
 =\inf_{\rm rules}\max\{\Delta(p,q),\Delta(q,p)\}=B_n(p,q).
\]
A single rule has excess $B_n(p,q)$ at every ordered pair. With a cap, write $W=M_H-\delta$. For every ordered pair,
\[
 \max\{W,c B_n(p,q)\}\le\mathcal E_{n,H}(p,q)
             \le W+B_n(p,q)
\]
for an absolute $c>0$. For the average and maximum of the two orders the lower bound holds with $c=1$.
\end{thm}

\begin{proof}
Suppose $1>p>q>0$, using complementation of both bits for the opposite inequality. Write $Z=X-Y$. In the two experiments with orders $(p,q)$ and $(q,p)$ the probabilities of $Z=1,-1$ respectively are
\[
 (\delta+u,u),\qquad (v,\delta+v),
\]
where $2u,2v$ are the two excesses. In either direction the relative entropy of the stopped transcript is at most
\[
 n\{\KL(p\Vert q)+\KL(q\Vert p)\}=n\delta\lambda
\]
using binary divergences. Indeed the conditional log likelihood increments are bounded at these parameters, so the expected sum follows by integrability of the sampling times. Apply data processing to $Z$, reverse the sign in the second comparison and average the two comparisons by joint convexity. With $b=(u+v)/2$ this gives
\[
 \delta\log((\delta+b)/b)\le n\delta\lambda .
\]
It yields the average lower bound. For the pointwise assertion use just the event $Z=-1$ in the comparison from the second experiment to the first. If $u<\delta$, binary divergence gives $n\delta\lambda\ge\delta\log(\delta/u)-\delta$. Thus $u\ge\delta\exp(-1-n\lambda)$, sufficient when $n\lambda$ is bounded away from zero. For small $n\lambda$ use Lemma~\ref{le:lower} with $a=p(1-p)$ and $b_i\le n-1$. Since $\delta=(e^\lambda-1)q(1-p)\le2\lambda a$ for $\lambda\le1$, this gives $u\ge c'a/n$ when $n\lambda$ is sufficiently small. Also $B_n\le 4a/n$ there.

At $p=q$ interior compare $(p+h,p-h)$ to $(p,p)$ and write $a=p(1-p)$. The transcript divergence is at most $nh^2/a+o(h^2)$. In the entropy variational inequality use the test $thZ$. Its mean under the alternative is $2th^2$ and its log moment generating function under the null is $t^2h^2\Delta(p,p)/2+o(h^2)$. Optimizing over fixed $t$ gives $\Delta(p,p)\ge 2a/n$.

For attainment use the walk of \cite[Theorem 2]{EC} with increments $A_s-B_s$. Stop at the first positive time of return to zero or arrival at $\pm n$. On return put $Y=X$ and otherwise put $Y=B_1$. The two directions of first return have equal probability, since reflecting the increments of a returning path interchanges equal counts of upward and downward steps. Thus replacing $B_1$ by $X$ on these paths preserves the law, also if returns are accepted only through time $H$. The mean number of pairs is at most $n$ by the two exit identities in Lemma~\ref{le:heights}, now with a single walk starting in either direction. The number of moves to exit has a geometric tail bound for fixed parameters with nonzero departure probability. For $p>q$ the probability of a negative exit is
\[
 q(1-p)\left(\sum_{r=0}^{n-1}e^{r\lambda}\right)^{-1}
       =\frac{\delta}{e^{n\lambda}-1}.
\]
At equality each direction has exit probability $a/n$. Deterministic coins give zero excess directly.

If interrupted at $H$ put $Y=B_1$. The mismatch event is contained in the union of eventual outer exit and survival through time $H$ of a walk that eventually returns before outer exit. For the unrestricted walk survival through $H$ has probability $M_H$ by Lemma~\ref{le:ring}, and never returning has probability $\delta$ by letting the outer height tend to infinity. This proves the upper bound. The cap lower bound is Lemma~\ref{le:ring}.
\end{proof}

In particular a fixed pair of distinct interior coins has optimal excess of order $\exp(-n\lambda)$ once $W$ is at most this large. The logarithm of the odds ratio is the exponent, even for a rule evaluated in only one order.

There is a sharper conclusion when both constraints contribute on the same scale. The error forced by atypical final counts then adds to the error forced by mean spending.

\begin{thm}[Additivity at the binary transition]\label{th:transition}
Fix distinct interior parameters $p,q$. Uniformly in $H\ge n$ as $n\to\infty$, the infimum of the average excess over the two orders, the infimum of their maximum, and the excess of the capped walk in Theorem~\ref{th:coins} are all asymptotic to
\[
 B_n(p,q)+M_H-\delta .
\]
Writing $s=\sqrt{pq}+\sqrt{(1-p)(1-q)}$, $r=\sqrt{pq}/s$ and $z=e^{-\lambda/2}$, the second term satisfies
\[
 M_H-\delta\sim\frac{z}{(1-z)^2\sqrt{\pi r(1-r)}}\,H^{-3/2}s^{2H}.
\]
\end{thm}
\begin{proof}
Take $p>q$ and call the two experiments $F$ and $R$ in the order used above. Pad both streams to $H$ and put $S=\sum_{t=1}^H(A_t-B_t)$. For positive integers $l$,
\[
 F(S=-l)=s^{2H}z^l\PP_{r,r}(S=-l),\qquad
 W=M_H-\delta=2\E_F(-S)_+/H .
\]
The probability under $r,r$ is $O(H^{-1/2})$ uniformly in $l$ and asymptotic to $(4\pi H r(1-r))^{-1/2}$ for fixed $l$. Indeed Fourier inversion uses the $H$th power of $1-2r(1-r)(1-\cos t)$ on $[-\pi,\pi]$, bounded by $e^{-cHt^2}$. Scaling by $\sqrt H$ and integrating gives the stated limits. Summing with weights $lz^l$ proves the formula. Restricting to $1\le l\le\log n$ retains a fraction $1-o(1)$ of $W$.

It suffices to consider sequences with $W=O(B_n)$ and rules with average excess at most $W+B_n$. If $W/B_n$ tends to infinity the result follows from the cap comparison alone, and these alternatives cover subsequences. Write $u=F(Z=-1)$, $v=R(Z=1)$ as in the preceding proof. Both are $O(B_n)$. Let $L$ be the log likelihood ratio of $R$ to $F$ on the stopped transcript, excluding the padding. We claim
\begin{equation}\label{eq:terminal}
 F(Z=-1,\ L\le n\lambda/2)\ge W/2-o(B_n).
\end{equation}
Indeed conditional on the full counts, $\E(Z\mid\text{counts})=S/H$ by Lemma~\ref{le:ring}. Hence $F(Z=-1,-\log n\le S<0)\ge (1-o(1))W/2$. When at most $\sqrt n$ draws remain unread in total, the full log likelihood $-\lambda S$ differs from $L$ by at most $C\sqrt n$, so this event implies the desired likelihood bound. Otherwise at least one stream has $\sqrt n/2$ or more independent unread draws conditional on the transcript. The largest atom of their binomial count is $O(n^{-1/4})$ by Stirling's formula. The probability of the indicated interval for $S$ on such transcripts with $Z=-1$ is therefore at most $C u(1+\log n)n^{-1/4}=o(B_n)$. This proves \eqref{eq:terminal}, with the reversed assertion following likewise.

Apply the entropy comparison now to three events
\[
 D_-=\{Z=-1,\ L>n\lambda/2\},\qquad
 D_+=\{Z=1,\ L<-n\lambda/2\},\qquad
 (D_-\cup D_+)^c .
\]
Put $a=(R(D_-)+F(D_+))/2$ and $b=(F(D_-)+R(D_+))/2$. The likelihood bound $R(Z=-1,D_-^c)\le e^{n\lambda/2}u$ and its reverse give $a=\delta+o(1/n)$. By \eqref{eq:terminal},
$b\le(u+v-W)/2+o(B_n)$. Averaging the two data processing inequalities with the first two cells exchanged gives
\[
 (a-b)\log(a/b)\le n\delta\lambda .
\]
Since $b=O(B_n)$ and $a-b=\delta+o(1/n)$, it follows that $b\ge(1-o(1))\delta e^{-n\lambda}$. Thus the average excess $u+v$ is at least $W+B_n-o(B_n)$. The capped walk has equal excess in both orders and attains the matching upper bound.
\end{proof}

Thus the two costs are comparable precisely in the window
\[
 H=\frac{n\lambda-\tfrac32\log n}{-2\log s}+O(1).
\]
In particular, equating only their exponential factors would misplace the transition by a growing number of draws.

\section{One batch with random size}

A one-batch rule decides how many fresh observations to request from each stream using only $X$ and private randomness. It pays for every requested observation. Denote the infimum under these restrictions by $\mathcal E^{\rm batch}_{n,H}$. The upper bound below even chooses equal total sizes independently of $X$.

\begin{thm}[One random batch]\label{th:batch}
One universally valid one-batch rule attains the following optimal orders at equality, uniformly in $H\ge n$, without knowing the support or its ordering.
\[
 \mathcal E^{\rm batch}_{n,H}(P,P)\asymp
 \begin{cases}
 n^{-1}+H^{-1/2},&P\text{ fixed, finite and nondegenerate},\\
 n^{1/a-1},&p_i\asymp i^{-a},\quad a>1 .
 \end{cases}
\]
The comparison constants may depend on $P$. For arbitrary pairs the one-batch excess is at least
\[
 \sum_i\left(\min(p_i,q_i)-p_i[1-(1-q_i)^n]\right)_+.
\]
\end{thm}

\begin{proof}
The expected number of requested second draws conditional on any retained $i$ is at most $n$, by applying the universal constraint with a point mass at $i$ for the first law. The probability of seeing $i$ among these draws is at most $1-(1-q_i)^n$ by concavity. The output must have been observed, proving the lower bound. At power-law equality, summing over $i\ge D n^{1/a}$ gives the stated order. The finite lower bound follows from Theorem~\ref{th:equality}.

\smallskip\noindent
\emph{An identity for probability vectors.}
Choose decreasing numbers $1=b_0>b_1>\cdots>b_J=0$ with $b_j\le b_{j-1}/2$, and nondecreasing positive integer sizes $t_1,\ldots,t_J$. Select $j$ with probability $w_j=b_{j-1}-b_j$ and read $t_j$ pairs. Let $x,y$ be their empirical laws. For $b>0$ let
\[
 z_i=\operatorname{clip}\left(\frac{1-b}{b}(x_i-y_i),-\frac{y_i}6,\frac{y_i}6\right),\qquad
 e_i=z_i-y_i\sum_k z_k,\qquad
 f_b=(1-b)(x-y)-b e ,
\]
where clipping projects onto the indicated interval. Here $e$ is a temporary correction vector. Put $f_0=x-y$ and note that $f_1=0$. Each $f_b$ has sum zero and $|e_i|\le y_i/3$.

Given the tables at $j$, denote by $K_j f$ the average of $f$ on two independently and uniformly subsampled tables of size $t_{j-1}$ without replacement. For $j=1$ take the preceding term to be zero. Form
\[
 h_j=f_{b_j}(x,y)-K_j f_{b_{j-1}},\qquad
 y^*=x-h_j/w_j .
\]
The vector $y^*$ is a probability vector. Indeed $h_j$ has sum zero, $K_j$ preserves the means of both tables, and
\[
 |h_{j,i}-w_j(x_i-y_i)|\le (b_{j-1}+b_j)y_i/3\le w_j y_i .
\]
Use a maximal coupling of $x$ and $y^*$ conditional on the retained row. The conditional law of $X$ given the tables is $x$. Subsampling restores the preceding unconditional table law, whence
\[
 \sum_j w_j\E y^* = P-\sum_j \E h_j=P-\E f_0=Q.
\]
The conditional averages are finite sums. For implementation, the correction uses the mean of each clipped coordinate and the means of its products with the second empirical frequencies. These need only one- and two-label hypergeometric sums, by linearity.
\smallskip

\noindent\emph{Risk bound.}
Write $\|v\|=\sum_i|v_i|/2$. At equality the mismatch is
\begin{equation}\label{eq:batch}
 \sum_j \E\|h_j\|\le M_{t_J}+2\sum_{j<J}\E\|f_{b_j}\|.
\end{equation}
For size $t$ and $0<b<1$,
\begin{equation}\label{eq:clip}
 \E\|f_b\|\le C\sum_i\min\{p_i,\sqrt{p_i/t}\}\exp(-c t b^2p_i).
\end{equation}
Indeed before centering the clipped vector, the absolute residual at $i$ is at most $|x_i-y_i|$ and vanishes if $|x_i-y_i|\le b y_i/6$. Centering the residual increases its $\ell^1$ norm by at most a factor two. Bernstein's inequality for $y_i<p_i/2$ or $|x_i-y_i|> b p_i/12$ and Cauchy--Schwarz prove the estimate when $tp_i\ge1$. For the other indices use $\E|x_i-y_i|\le 2p_i$.

\smallskip\noindent
\emph{Choosing the sizes.}
For $n\ge 2$ put $k=\lfloor\log_2 n\rfloor$ and set
\[
 d_j=4+\min(j,k-j),\qquad
 t_j=\min\left\{H,\left\lceil\frac{n\,2^j}{4d_j^2}\right\rceil\right\}
 \quad(1\le j\le k).
\]
Use the first index reaching $H$ as $J$, or $k$ in its absence. Take $b_j=2^{-j}$ for $j<J$ and $b_J=0$. The sizes are nondecreasing since $2(4/5)^2>1$. The mean is at most
$1+(n/2)\sum_{j=1}^k d_j^{-2}\le n$
by summing the two inverse-square tails. The terminal size is at least $c\min\{H,n^2\}$. For $n=1$ one pair suffices.

For finite support, put $u=k-j$ in the nonterminal sum. Then
\[
 t_j^{-1/2}\le C n^{-1}2^{u/2}(4+u),\qquad
 t_j b_j^2\ge c 2^u/(4+u)^2.
\]
For every fixed positive $p_i$, the corresponding terms in \eqref{eq:clip} thus sum to $O_{p_i}(1/n)$. Lemma~\ref{le:growth} bounds the terminal term.

For a power law, the sum in \eqref{eq:clip} is bounded by
\[
 C t^{1/a-1}
 \begin{cases}
 1,&1<a<2,\\
 1+\log(1/b),&a=2,\\
 b^{2/a-1},&a>2.
 \end{cases}
\]
To see this, sum the mass bound above $t^{1/a}$ and the square-root bound below it. In the latter sum, terms below $(tb^2)^{1/a}$ form an exponentially decreasing dyadic tail. If this cutoff is below one, the displayed bounds still dominate the full square-root sum. Substituting $t_j\ge n 2^j/[4(4+j)^2]$ and $b_j=2^{-j}$ gives $O(n^{1/a-1})$ after summing, since the geometric factor is $2^{-j(1-1/a)}$ for $a\le2$ and $2^{-j/a}$ for $a>2$, times a polynomial in $j$. The terminal estimate follows from Lemma~\ref{le:growth} by splitting at $t_J^{1/a}$.
\end{proof}

The gain in the finite case requires cancellation across sizes. If the size is independent of the inputs and validity is imposed separately at each size, then at least half the probability is on sizes at most $2n$. Lemma~\ref{le:ring} then forces order at least $n^{-1/2}$ at every fixed nondegenerate finite law.

\section{Deterministic checkpoints}

Suppose the service offers at most $k$ fixed cumulative sample sizes $t_1<\cdots<t_k\le H$. The first batch is purchased on every call and includes the retained observation. After each batch one can return a partner or buy the next batch on both streams. All draws in a purchased batch count. Optimize over these grids as well as the rules. Write $\mathcal E^{(k)}_{n,H}$ for the resulting infimum.

\begin{thm}[Cost of checkpoints]\label{th:grid}
Let $P$ be nondegenerate with $\sum_i\sqrt{p_i}<\infty$. For every fixed $k\ge1$,
\[
 \mathcal E^{(k)}_{n,H}(P,P)
 \asymp H^{-1/2}+
 n^{-(1-2^{-k})}(\log n)^{1/2-2^{-k}}
\]
as $n\to\infty$, uniformly in $H\ge n$. The upper rule does not need $P$. For $H\ge n^2$ the least number of checkpoints needed to achieve order $1/n$ is asymptotic to $\log_2\log n$. More precisely, there are rules with $\lceil\log_2\log n\rceil+1$ checkpoints and this risk, and every sequence attaining this order needs at least $(1-o(1))\log_2\log n$ checkpoints.
\end{thm}

\begin{proof}
First consider any finite grid with last point $t_k$. Denote the mismatch at equality by $\varepsilon$. Choose a fixed label of mass $p\in(0,1)$ and increase its mass in the second law by $\eta>0$, rescaling the rest. The new mismatch must be at least $\eta$. On the first $t$ observations the likelihood ratio $L$ of the new to the old experiment satisfies for each fixed $r>1$ and sufficiently small $\eta$
\[
 \E L^r=\left[p(1+\eta/p)^r+(1-p)(1-\eta/(1-p))^r\right]^t
            \le \exp(C_{p,r}t\eta^2).
\]
If the probability of a mismatch already returned by $t_j$ under the new law is at most $\eta/2$, universal spending implies
\begin{equation}\label{eq:next}
 t_{j+1}\le 2n/\eta\qquad(j<k).
\end{equation}

For fixed $k$ set
\[
 T_j=n^{2-2^{1-j}}(\log n)^{-1+2^{1-j}}.
\]
If $\varepsilon\le T_k^{-1/2}$, we claim $t_j\le C_j T_j$ by induction, starting from $t_1\le n$. For $j<k$ take $\eta=c_j\sqrt{(\log n)/T_j}$. By H\"older the probability of the early mismatch after the change is bounded by
\[
 \varepsilon^{1-1/r}\exp(C_{p,r}C_j c_j^2\log n/r).
\]
Since $1-2^{-j}<1-2^{-k}$, first choosing $r$ large and then $c_j$ small makes this $o(\eta)$. Now \eqref{eq:next} gives the induction since $T_{j+1}=n\sqrt{T_j/\log n}$. Lemmas~\ref{le:ring} and~\ref{le:growth} force $\varepsilon\gtrsim t_k^{-1/2}$, proving the lower bound. A shorter grid only increases this lower order.

We describe the upper construction using increasing cycle lengths $s_1,\ldots,s_k$. Purchase $s_1$ cycle pairs and, if $k>1$, an independent pilot of $s_1$ pairs. At every checkpoint return a successful match immediately after the purchased batch. On failure at $j<k$, end the cycle and complete the matching if the pilot empirical variation exceeds $b_j$. Otherwise extend the cycle to $s_{j+1}$, purchasing a fresh pilot of $s_{j+1}$ pairs if $j+1<k$. At the last stage complete the cycle without a pilot. The cumulative amounts purchased are deterministic checkpoints. As in the proof of Theorem~\ref{th:equality}, condition on independent pilots to see validity. Their use here costs a full batch even on a successful stage.

Write $V_s$ for the pilot variation. Changing one observation changes it by at most $1/s$, so the bounded differences inequality gives one-sided tails at most $\exp(-s z^2)$ at distance $z$ from $M_s$. Consequently for all laws,
\[
 M_s\PP(V_s\le b)\le b+C/\sqrt s .
\]
Independence of the pilots and the scan bounds the mean by
\begin{equation}\label{eq:gridcost}
 2s_1+2\sum_{j<k}s_{j+1}(b_j+C/\sqrt{s_j}).
\end{equation}
At equality $M_s\le C_P/\sqrt s$. The mismatch is at most
\begin{equation}\label{eq:gridloss}
 M_{s_k}+\sum_{j<k}M_{s_j}\PP(V_{s_j}>b_j).
\end{equation}

For fixed $k$, take $s_j=\lfloor c_k T_j\rfloor$ up to truncation at $\lfloor H/(2k)\rfloor$, ending the grid as soon as this cutoff is reached. Use $b_j=3\sqrt{(\log n)/s_j}$. Since the first term in \eqref{eq:gridcost} is at most $2c_k n$ and each subsequent term is $O(\sqrt{c_k}\,n)$, a sufficiently small $c_k$ works. The total cost is at most $2k s_{\rm last}\le H$. The early probabilities in \eqref{eq:gridloss} are $O(n^{-4})$ for large $n$, giving the desired order. All asymptotic schedules can use a single pair for bounded $n$.

Now take $k=\lceil\log_2\log n\rceil+1$, $u=k-j$, and use
\[
 s_j=\left\lfloor c n^2\exp(-2^{1-j}\log n)\,2^{-3u}\right\rfloor,
 \qquad b_j=4\sqrt{2^u/s_j}.
\]
The smallest unrounded length tends to infinity and the lengths grow by at least a factor four for large $n$. Thus the total cost is at most $H$ for small $c$. We have $s_1\le cn$ and $s_{j+1}/\sqrt{s_j}\le C\sqrt c\,n\,2^{-3u/2}$. The sum in \eqref{eq:gridcost} is bounded by a convergent geometric series times $C\sqrt c\,n$. For $u$ above a constant depending on $P$ the early probabilities are bounded by $\exp(-4\cdot 2^u)$. Since $s_j^{-1/2}\le C_c n^{-1}2^{3u/2}\exp(2^u/2)$, \eqref{eq:gridloss} is $O_P(1/n)$.

Finally suppose $\varepsilon\le A/n$ with a growing number of checkpoints. While $t_j\le c_A n^2/\log n$, take $\eta=(t_j\log n)^{-1/2}$. Under the new law the log likelihood ratio on the first $t_j$ observations has mean at most $C_p t_j\eta^2$ and summands of range at most $C_p\eta$. Hoeffding's inequality bounds its probability of exceeding a sufficiently large fixed $D_p$ by $n^{-3}$. The early mismatch probability is at most $e^{D_p} A/n+n^{-3}\le\eta/2$ for small enough $c_A$ depending also on $p$. Hence $t_{j+1}\le 2n\sqrt{t_j\log n}$. The last point is at least a constant times $n^2$ by the cap lower bound. At the first index $r$ above $c_A n^2/\log n$, iteration gives
\[
 c_A n^2/\log n<t_r\le 4 n^2\log n\,(n\log n)^{-2^{1-r}} .
\]
Thus $2^{1-r}\log n=O(\log\log n)$, proving the claimed necessity.
\end{proof}

\section{A retained list from an unknown drafter}
Here the first draw is a random subset $S$ of a finite vocabulary, the first simulator law $\mu$ is unknown and the target distribution $p$ is given. A hit means $Y\in S$. Only this first list is eligible. Additional lists are independent auxiliary queries from $\mu$. For a known law write
\[
 R(\mu,p)=\max_A\{p(A)-\mu(S\cap A\ne\varnothing)\}
\]
for the least miss probability. The usual cut formula \cite{SpecTr,TP,Ercan} follows by routing mass from lists to incident tokens with capacities $\mu$ and $p$ at the ends, then coupling residual masses arbitrarily.

\begin{prop}[Sharp simulation penalty]\label{pr:list}
With at most $H$ list draws including the retained one, the least miss probability among universally marginal-preserving rules equals $\E R(\widehat\mu_H,p)$ simultaneously for all $\mu$. The sharp worst-case increase over known-law verification at each fixed $p$ is
\[
 \sup_\mu\big(\E R(\widehat\mu_H,p)-R(\mu,p)\big)
      =\E\TV(\widehat p_H,p)
      =\sum_i p_i(1-p_i)
        \PP\big\{\operatorname{Bin}(H-1,p_i)=\lfloor Hp_i\rfloor\big\}.
\]
\end{prop}
\begin{proof}
The completeness argument of Lemma~\ref{le:ring} with one batch forces the conditional output law $p$ given the list counts. The retained list then has law $\widehat\mu_H$. Compute an optimal empirical flow and sample from its conditional row for that list. This gives the first assertion, a known-target version of the empirical principle in \cite{EC}.

Couple each of the $H$ lists independently to a target using an optimal population plan. On the resulting file the empirical mixture of pairs has target law $\widehat p_H$. Moving its target marginal to $p$ by maximal coupling adds at most $\TV(\widehat p_H,p)$ to the empirical miss fraction. Take expectations. Equality holds for singleton lists with label law $p$, where every target change is a miss. Finally for $Z\sim\operatorname{Bin}(H,p_i)$ evaluate $\E(Z/H-p_i)_+$ by writing $Z$ as a sum of indicators and conditioning on one success in the first term. Subtracting the second term leaves the displayed binomial mass.
\end{proof}

This criterion measures reuse of the original list. The auxiliary queries can be expensive. If all sampled tokens are eligible for verification, the optimization problem changes. For a countable singleton law with an unknown second sampler, the preceding sections instead quantify how far one can reduce the cost by deciding whether to continue on each call.


\clearpage
\begin{thebibliography}{99}\raggedright
\bibitem{BK} D. Berend and A. Kontorovich, On the convergence of the empirical distribution, \arc{1205.6711}, 2012.
\bibitem{CKW} D. Cohen, A. Kontorovich and G. Wolfer, Learning discrete distributions with infinite support, \emph{Adv. Neural Inf. Process. Syst.} \textbf{33} (2020), 3942--3951.
\bibitem{EC} E. Ercan, Optimal couplings from a sample, 2026, \href{https://doi.org/10.5281/zenodo.25774024}{doi:10.5281/zenodo.25774024}.
\bibitem{Ercan} E. Ercan, Optimal draft lists and verification for speculative decoding with an uncertain target, 2027, \href{https://doi.org/10.5281/zenodo.25871641}{doi:10.5281/zenodo.25871641}.
\bibitem{Fatras} K. Fatras, Y. Zine, R. Flamary, R. Gribonval and N. Courty, Learning with minibatch Wasserstein: asymptotic and gradient properties, \emph{Proc. Mach. Learn. Res.} \textbf{108} (2020), 2131--2141.
\bibitem{KCG} E. Kaufmann, O. Capp\'e and A. Garivier, On the complexity of best-arm identification in multi-armed bandit models, \emph{J. Mach. Learn. Res.} \textbf{17} (2016), no. 1, 1--42.
\bibitem{Lee} H. Lee, Sample-only coupling with a retained draw, \arc{2612.50499}v1, 31 December 2026.
\bibitem{RG} C.-h. Rhee and P. W. Glynn, Unbiased estimation with square root convergence for SDE models, \emph{Oper. Res.} \textbf{63} (2015), 1026--1043.
\bibitem{SpecTr} Z. Sun, A. T. Suresh, J. H. Ro, A. Beirami, H. Jain and F. Yu, SpecTr: Fast speculative decoding via optimal transport, \arc{2310.15141}, 2023.
\bibitem{TP} R. K. Thomas and A. Pal, Global resolution: Optimal multi-draft speculative sampling via convex optimization, \emph{ICLR}, 2026, \arc{2511.15898}.
\end{thebibliography}
\end{document}